\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{An explicit species formula for the gamma invariant}
\author{Wong Sui Long}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $k$ be a field of characteristic $p>0$, $G$ a finite group, and $M$ a finite-dimensional $kG$-module. Benson and Symonds introduced the gamma invariant $\gamma_G(M)$ to measure the exponential growth rate of the dimension of the nonprojective part of $M^{\otimes n}$. They proved that this invariant equals the maximum of $|s(M)|$ over all core-bounded species $s$. Using a theorem of Coulembier and Flake, we reduce the calculation of this maximum to an explicit family of species on the elementary abelian $p$-subgroups of $G$. We apply this formula to answer three questions of Benson. Specifically, we prove that $\gamma_G(M\otimes M^\vee)=\gamma_G(M)^2$, that $\gamma_G(M)$ is an algebraic integer, and that every value of $\gamma_G(M)$ strictly between $1$ and $2$ is of the form $2\cos(\pi/p^j)$ for some positive integer $j$. For fixed $p$ and $p$-rank, only finitely many values of $\gamma_G(M)$ lie in any bounded interval.
\end{abstract}

\section*{Introduction}

Let $k$ be an algebraically closed field of characteristic $p>0$, $G$ a finite group, and $M$ a finite-dimensional $kG$-module. Write $\operatorname{core}_G(Y)$ for the nonprojective part of $Y$. The gamma invariant of $M$ is $\gamma_G(M)=\lim_{n\to\infty}\bigl(\dim_k\operatorname{core}_G(M^{\otimes n})\bigr)^{1/n}$. Benson and Symonds \cite[Theorems~7.2 and~9.16]{BensonSymonds} proved that
\begin{equation}\label{eq:benson-symonds}
\gamma_G(M)=\max_{E\le G}\gamma_E(M|_E),
\qquad
\gamma_G(M)=\max_s |s(M)|,
\end{equation}
where $E$ ranges over the elementary abelian $p$-subgroups of $G$ and $s$ ranges over the core-bounded species of the Green ring $a_k(G)$.

Together, these identities reduce the computation of $\gamma_G(M)$ to the study of core-bounded species on elementary abelian $p$-groups. In Section~1 we identify an explicit family of such species sufficient to compute $\gamma_G(M)$. We give applications in Section~2 and prove the formula in Section~3.

\section{Species formula for the $\gamma$-invariant}\label{sec:species-formula}

Let $E$ be a nontrivial elementary abelian $p$-group of rank $r$, and set $m=p^{r-1}$ and $q=p^r$. Given an embedding $\iota:E\hookrightarrow(k,+)$, we identify $E$ with a subgroup of $\mathrm{SL}_2(k)$ via $g\mapsto\left(\begin{smallmatrix}1&\iota(g)\\0&1\end{smallmatrix}\right)$. Let $V$ be the standard $\mathrm{SL}_2(k)$-module and set $S_\iota=(\operatorname{Sym}^{m-1}V)|_E$. Write $L(a)$ for the simple rational $\mathrm{SL}_2(k)$-module of highest weight $a$. We use the following form of~\cite[Theorem~3.21]{CoulembierFlake}.

\begin{theorem}[Coulembier--Flake]\label{thm:coulembier-flake}
For every finite-dimensional $kE$-module $M$ and every embedding $\iota$, there exist nonnegative integers $c_0,\ldots,c_{q-1}$ such that
\[
S_\iota\otimes M
\cong \bigoplus_{a=0}^{q-1}
\Bigl(\bigl(\operatorname{Sym}^{m-1}V\otimes L(a)\bigr)|_E\Bigr)^{\oplus c_a}.
\]
In particular, $U_M:=\bigoplus_{a=0}^{q-1}(\operatorname{Sym}^{m-1}V\otimes L(a))^{\oplus c_a}$ is a tilting lift of $S_\iota\otimes M$.
\end{theorem}

\begin{definition}\label{def:kappa}
Choose a tilting lift $U_M$ of $S_\iota\otimes M$ and define
\[
\kappa_\iota(M):=\frac{F_q(U_M)}{F_q(\operatorname{Sym}^{m-1}V)},
\]
where $F_q(U):=(\operatorname{ch} U)(e^{\pi i/q})$ and $\operatorname{ch} U$ denotes the formal character of $U$.
\end{definition}
The following estimate establishes the well-definedness of $\kappa_\iota$.
\begin{lemma}\label{lem:tilting-core-estimate}
For every finite-dimensional tilting $\mathrm{SL}_2(k)$-module $U$, we have
\[
F_q(U)\le \dim\operatorname{core}_E(U|_E)\le(q-1)F_q(U).
\]
In particular, $F_q(U)=\gamma_E(U|_E)$.
\end{lemma}
\begin{proof}
Write $T(d)$ for the indecomposable tilting module of highest weight $d$. By additivity of $F_q$ and the core dimension, it suffices to consider $U=T(d)$.

Suppose first that $d<q-1$. The indecomposable tilting module $T(d)$ is a direct summand of $V^{\otimes d}$. Since the action of $g\in E$ on $V^{\otimes d}$ depends polynomially on $\iota(g)$ with degree at most $d$, every $E$-orbit spans a space of dimension at most $d+1<q$. This rules out a free summand, so $\operatorname{core}_E(T(d)|_E)=T(d)|_E$.
Each Weyl factor $\Delta(j)$ of $T(d)$ has highest weight $j\le d$ and dimension $j+1$~\cite[\S2.2]{SuttonTubbenhauerWedrichZhu}. Its character gives
\[
1\le F_q(\Delta(j))=\frac{\sin((j+1)\pi/q)}{\sin(\pi/q)}\le j+1.
\]
The lower bound follows from $1\le j+1\le q-1$, and the upper bound from the triangle inequality. Thus $F_q(\Delta(j))\le j+1\le(q-1)F_q(\Delta(j))$. Summing over the Weyl factors gives the desired bounds.

For $d\geq q-1$, we show by induction that $T(d)|_E$ is projective and $F_q(T(d))=0$. For $d=q-1$, we have $T(q-1)=\operatorname{Sym}^{q-1}V$, whose restriction identifies with $k[t]_{<q}$ under the action $g\cdot f(t)=f(t+\iota(g))$. Evaluation on $\iota(E)$ identifies this with the regular module $kE$. Moreover, $F_q(T(q-1))=\sin(\pi)/\sin(\pi/q)=0$.

Now suppose $d>q-1$. The tilting module $T(d-1)\otimes V$ contains $T(d)$ with multiplicity one, and all other indecomposable summands have smaller highest weight. By induction, $(T(d-1)\otimes V)|_E$ is projective, so each summand has projective restriction. By the first part of the proof, every other indecomposable summand $T(j)$ therefore satisfies $q-1\leq j<d$, so $F_q(T(j))=0$ by induction. Thus
\[
F_q(T(d))=F_q(T(d-1)\otimes V)=F_q(T(d-1))F_q(V)=0.
\]
Applying the inequalities to $U^{\otimes n}$, using the multiplicativity of $F_q$, and taking $n$th roots as $n\to\infty$ gives $F_q(U)=\gamma_E(U|_E)$.
\end{proof}

\begin{lemma}\label{lem:kappa-properties}
The map $\kappa_\iota$ is well defined. Moreover, $\kappa_\iota$ is a positive core-bounded species on $a_k(E)$ satisfying $\kappa_\iota(M^\vee)=\kappa_\iota(M)$ for every finite-dimensional $kE$-module $M$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:tilting-core-estimate}, $F_q(U_M)=\gamma_E(S_\iota\otimes M)$ and $F_q(\operatorname{Sym}^{m-1}V)=\gamma_E(S_\iota)=\frac{\sin(m\pi/q)}{\sin(\pi/q)}>0$. Hence
\[
\kappa_\iota(M)=\frac{\gamma_E(S_\iota\otimes M)}{\gamma_E(S_\iota)},
\]
which is independent of the choice of tilting lift.

Taking $U_k=\operatorname{Sym}^{m-1}V$ gives $\kappa_\iota(k)=1$. The direct sum $U_M\oplus U_N$ lifts $S_\iota\otimes(M\oplus N)$, so additivity of $F_q$ gives additivity of $\kappa_\iota$. For multiplicativity, the two tilting modules $U_M\otimes U_N$ and $\operatorname{Sym}^{m-1}V\otimes U_{M\otimes N}$ both restrict to $S_\iota^{\otimes2}\otimes M\otimes N$. By Lemma~\ref{lem:tilting-core-estimate} their $F_q$-values agree, giving
\[
F_q(U_M)F_q(U_N)=F_q(\operatorname{Sym}^{m-1}V)\,F_q(U_{M\otimes N}).
\]
Dividing by $F_q(\operatorname{Sym}^{m-1}V)^2$ gives $\kappa_\iota(M)\kappa_\iota(N)=\kappa_\iota(M\otimes N)$. Thus $\kappa_\iota$ defines a species on $a_k(E)$.

By the above ratio and~\cite[Theorem~1.2(i), (xiii)]{BensonSymonds}, we have $0\le\kappa_\iota(M)\le\gamma_E(M)\le\dim\operatorname{core}_E(M)$. Thus $\kappa_\iota$ is positive and core-bounded. Since $S_\iota$ is self-dual, the dual invariance of $\gamma_E$~\cite[Theorem~1.2(viii)]{BensonSymonds} gives $\kappa_\iota(M^\vee)=\kappa_\iota(M)$.
\end{proof}

\begin{theorem}[Species formula for the $\gamma$-invariant]\label{thm:species-formula}
Let $k$ be an algebraically closed field of characteristic $p>0$, let $G$ be a finite group, and let $M$ be a finite-dimensional $kG$-module. Then
\[
\gamma_G(M)=
\max_{\substack{
1\ne E\le G\text{ elementary abelian }p\text{-subgroup}\\
\iota:E\hookrightarrow(k,+)}}
\kappa_\iota(M|_E).
\]
For an arbitrary field $k$ of characteristic $p$, the right-hand side is computed over an algebraic closure $\bar{k}$ of $k$, with $M$ replaced by $\bar{k}\otimes_k M$. The empty maximum is interpreted as $0$.
\end{theorem}

\section{Consequences}\label{sec:consequences}

We use the species formula to answer three questions in \S5.15 of Benson's memoir~\cite{Benson}.

Throughout this section, let $k$ be a field of characteristic $p>0$, $G$ a finite group, and $M$ a finite-dimensional $kG$-module. We may assume that $k$ is algebraically closed, since scalar extension preserves the gamma invariant~\cite[Lemma~2.11]{BensonSymonds} and commutes with tensor products and duals.

\begin{theorem}[Question~5.52]\label{thm:dual-square}
We have $\gamma_G(M\otimes M^\vee)=\gamma_G(M)^2$.
\end{theorem}
\begin{proof}
For any elementary abelian $p$-subgroup $1\ne E\le G$ and embedding $\iota:E\hookrightarrow(k,+)$, we have
\[
\kappa_\iota\bigl((M\otimes M^\vee)|_E\bigr)
=\kappa_\iota(M|_E)\,\kappa_\iota\bigl((M|_E)^\vee\bigr)
=\kappa_\iota(M|_E)^2,
\]
since $\kappa_\iota$ is multiplicative and invariant under duality, respectively. The result follows from the species formula and the positivity of $\kappa_\iota$.
\end{proof}

\begin{lemma}\label{lem:cyclotomic-species-values}
Let $E$ be a nontrivial elementary abelian $p$-group and $X$ a finite-dimensional $kE$-module. For every embedding $\iota:E\hookrightarrow(k,+)$, $\kappa_\iota(X)\in\mathbb Z[\xi_{2|E|}]$, where $\xi_n:=e^{2\pi i/n}$.
\end{lemma}
\begin{proof}
Set $q=|E|$ and $m=q/p$, and choose the tilting lift $U_X$ given by Theorem~\ref{thm:coulembier-flake}. Since $F_q$ is additive and multiplicative, we have
\begin{equation}\label{eq:species-character-sum}
\kappa_\iota(X)
=\frac{F_q(U_X)}{F_q(\operatorname{Sym}^{m-1}V)}
=\sum_{a=0}^{q-1}c_a F_q(L(a)).
\end{equation}
Since $\operatorname{ch}L(a)\in\mathbb Z[x,x^{-1}]$, we have $F_q(L(a))\in\mathbb Z[\xi_{2q}]$, and hence $\kappa_\iota(X)\in\mathbb Z[\xi_{2q}]$.
\end{proof}

\begin{theorem}[Question~5.55]\label{thm:algebraic-integrality}
$\gamma_G(M)$ is an algebraic integer. More precisely, if $r$ is the $p$-rank of $G$, then $\gamma_G(M)$ lies in $\mathbb Z[\xi_{2p^r}]$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:cyclotomic-species-values}, each $\kappa_\iota(M|_E)$ in the species formula lies in $\mathbb Z[\xi_{2|E|}]\subseteq\mathbb Z[\xi_{2p^r}]$, since $|E|$ divides $p^r$. Hence so does the maximum $\gamma_G(M)$.
\end{proof}

Benson and Symonds~\cite[Proposition~13.5]{BensonSymonds} showed that the gamma invariant takes only countably many values. We obtain the following stronger restriction on its values.

\begin{theorem}\label{thm:sine-products}
Let $r$ be the $p$-rank of $G$. Then $\gamma_G(M)$ is a finite sum of numbers of the form
\[
\prod_{j=1}^{r}\frac{\sin(t_j\pi/p^j)}{\sin(\pi/p^j)},
\qquad t_j\in\{1,\ldots,p\}.
\]
In particular, for fixed $p$ and $r$, only finitely many values of $\gamma_G(M)$ lie in any bounded interval.
\end{theorem}
\begin{proof}
The empty sum gives $0$, so we may assume that $\gamma_G(M)>0$. By the species formula, choose a nontrivial elementary abelian $p$-subgroup $E\le G$ and an embedding $\iota:E\hookrightarrow(k,+)$ such that $\gamma_G(M)=\kappa_\iota(M|_E)$. Write $h=\operatorname{rank} E$ and $q=p^h$. By~\eqref{eq:species-character-sum},
\[
\gamma_G(M)=\sum_{a=0}^{q-1}c_a F_q(L(a)).
\]
Write $a=\sum_{i=0}^{h-1}a_i p^i$ in base $p$. Then $L(a)\cong\bigotimes_{i=0}^{h-1}(\operatorname{Sym}^{a_i}V)^{[i]}$ by Steinberg's tensor product theorem. The $i$th Frobenius twist multiplies each weight by $p^i$, so the character formula gives
\[
F_q(L(a))=\prod_{i=0}^{h-1}
\frac{\sin\bigl((a_i+1)\pi/p^{h-i}\bigr)}{\sin\bigl(\pi/p^{h-i}\bigr)}.
\]
Taking $t_{h-i}=a_i+1$ and $t_j=1$ for $h<j\le r$ gives the desired expression.

There are only finitely many such products for fixed $p$ and $r$, and every nonzero factor is at least $1$. Hence, for any $b>0$, every value of $\gamma_G(M)$ below $b$ is a sum of fewer than $b$ nonzero products. There are only finitely many such sums.
\end{proof}

\begin{corollary}[Question~5.54]\label{thm:rates-below-two}
Let $r$ be the $p$-rank of $G$. If $\gamma_G(M)<2$, then $\gamma_G(M)$ is $0$, $1$, or $2\cos(\pi/p^j)$ for some $1\le j\le r$ with $p^j\ge 4$.
\end{corollary}
\begin{proof}
We may assume that $0<\gamma_G(M)<2$. Consider a factor of a product in Theorem~\ref{thm:sine-products}. By symmetry of sine, it has the form $\sin(t\pi/d)/\sin(\pi/d)$, where $d=p^j$ and $t$ is an integer with $0\leq t\leq d/2$. For $t=0,1$, the factor is $0,1$, respectively. For $t=2$, we have $d\ge 4$, so
\[
\frac{\sin(2\pi/d)}{\sin(\pi/d)}=2\cos(\pi/d)\ge\sqrt{2}.
\]
For $t\ge 3$, we have $d\ge 6$, so
\[
\frac{\sin(t\pi/d)}{\sin(\pi/d)}
\ge \frac{\sin(3\pi/d)}{\sin(\pi/d)}
=1+2\cos(2\pi/d)\ge 2.
\]
Since every nonzero product is at least $1$, exactly one nonzero product occurs in the sum. At most one factor in this product exceeds $1$, since otherwise the product would be at least $2$. Thus either $\gamma_G(M)=1$ or the exceptional factor corresponds to $t=2$, giving $\gamma_G(M)=2\cos(\pi/p^j)$ with $p^j\geq 4$.
\end{proof}
Each listed cosine $2\cos(\pi/p^j)$ is attained by a two-dimensional module for the elementary abelian group $C_p^j$, as Benson's examples show~\cite[Introduction~(xvi)]{Benson}.

\section{Proof of the species formula}
We first reduce to elementary abelian $p$-groups. The main idea is to reduce the support of an auxiliary module by successive hyperplane cuts while preserving tensor-power growth.
\begin{lemma}\label{thm:reduction-to-attainment}
To prove Theorem~\ref{thm:species-formula}, it suffices to show that for every nontrivial elementary abelian $p$-group $E$ and every finite-dimensional $kE$-module $M$ over an algebraically closed field $k$ of characteristic $p$, there exist a nontrivial subgroup $H\le E$ and an embedding $\iota:H\hookrightarrow(k,+)$ such that
\[
\gamma_E(M)=\kappa_\iota(M|_H).
\]
\end{lemma}
\begin{proof}
By extending scalars to $\bar{k}$~\cite[Lemma~2.11]{BensonSymonds}, we may assume that $k$ is algebraically closed. If $p\nmid |G|$, every $kG$-module is projective and both sides of the formula are zero. Thus we may suppose $p\mid |G|$.

By the first formula in \eqref{eq:benson-symonds}, choose a nontrivial elementary abelian $p$-subgroup $E\le G$ such that $\gamma_G(M)=\gamma_E(M|_E)$. Then, by the assumed statement, we have
\[
\gamma_G(M)=\gamma_E(M|_E)=\kappa_\iota(M|_H).
\]
Hence, we are done by the second formula in \eqref{eq:benson-symonds}.
\end{proof}
\subsection{Support and thick tensor ideals}
Let $k$ be algebraically closed of characteristic $p$ and fix $E=\langle g_1\rangle\times\cdots\times\langle g_r\rangle\cong C_p^r$. For a finite-dimensional $kE$-module $U$, its support $\mathcal V_E(U)$ is the set of directions $[w_1:\cdots:w_r]\in\mathbb P^{r-1}(k)$ for which $u_w:=\sum_{i=1}^r w_i(g_i-1)$ acts on $U$ with a Jordan block of size less than $p$. Equivalently, $[w]\in\mathcal V_E(U)$ if and only if $U$ is not free as a module over $k[u_w]\cong k[t]/(t^p)$.

The thick tensor ideal generated by $V$ is the smallest class of finite-dimensional $kE$-modules containing $V$ and closed under stable isomorphism, finite direct sums and summands, and tensoring with arbitrary finite-dimensional $kE$-modules. We also require that if two terms of a short exact sequence belong to the class, so does the third. We use Carlson's tensor product theorem~\cite{CarlsonVarieties} and a consequence of the Benson--Carlson--Rickard classification~\cite[Corollary~3.5]{BensonCarlsonRickard} together with the Avrunin--Scott identification of rank and cohomological support varieties~\cite{AvruninScott}.
\begin{theorem}\label{thm:support-properties}
Let $U$ and $V$ be finite-dimensional $kE$-modules. Then
\begin{enumerate}
    \item $\mathcal V_E(U\otimes V)=\mathcal V_E(U)\cap\mathcal V_E(V)$.
    \item If $\mathcal V_E(U)\subseteq\mathcal V_E(V)$, then $U$ belongs to the thick tensor ideal generated by $V$.
\end{enumerate}
\end{theorem}

Write $c_1^E(Y)=\dim\operatorname{core}_E(Y)$. We will use the following bounds on core dimensions.
\begin{lemma}\label{lem:core-dimension-bounds}
For a short exact sequence $0\to A\to B\xrightarrow{\pi}C\to0$ of finite-dimensional $kE$-modules, we have
\[
\begin{aligned}
c_1^E(B)&\le c_1^E(A)+c_1^E(C),\\
c_1^E(A)&\le c_1^E(B)+(|E|-1)c_1^E(C),\\
c_1^E(C)&\le c_1^E(B)+(|E|-1)c_1^E(A).
\end{aligned}
\]
More generally, if the inclusion $A\hookrightarrow B$ factors through a finite-dimensional $kE$-module $T$, then
\[
c_1^E(A)\le c_1^E(T)+(|E|-1)c_1^E(C).
\]
\end{lemma}
\begin{proof}
Write $P_A$ and $P_C$ for the projective parts of $A$ and $C$. By projectivity of $P_C$, the module $P_A\oplus P_C$ embeds in $B$. Since projective modules are injective, this embedding splits, giving the first inequality.

Suppose the inclusion $A\hookrightarrow B$ factors as $A\xrightarrow{u}T\xrightarrow{v}B$. Set $P=P_C\oplus(kE)^{c_1^E(C)}$ and define a surjection $\rho:P\to C$ by taking the identity on $P_C$ and sending the free generators of the second summand to a $k$-basis of $\operatorname{core}_E(C)$. Then $\dim\ker\rho=(|E|-1)c_1^E(C)$. Lift $\rho$ to a map $s:P\to B$ and set
\[
D=\{(t,x)\in T\oplus P:\pi(v(t))=\rho(x)\}.
\]
Projection onto $T$ gives an exact sequence $0\to\ker\rho\to D\to T\to0$. Also, $a\mapsto(u(a),0)$ embeds $A$ as a direct summand of $D$, with retraction $(t,x)\mapsto v(t)-s(x)\in A$. The first inequality now gives
\[
c_1^E(A)\le c_1^E(D)\le c_1^E(T)+\dim\ker\rho
=c_1^E(T)+(|E|-1)c_1^E(C).
\]
Taking $T=B$ gives the second inequality, and applying it to the dual sequence gives the third.
\end{proof}

\begin{lemma}\label{lem:support-comparison}
Let $M,U,V$ be finite-dimensional $kE$-modules and let $\lambda>0$. If $\mathcal V_E(U)\subseteq\mathcal V_E(V)$, then
\[
\frac{c_1^E(V\otimes M^{\otimes n})}{\lambda^n}\longrightarrow 0
\quad\Longrightarrow\quad
\frac{c_1^E(U\otimes M^{\otimes n})}{\lambda^n}\longrightarrow 0.
\]
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:support-properties}(2), $U$ lies in the thick tensor ideal generated by $V$. Since $V$ satisfies the hypothesis, it suffices to check that the class of modules $X$ for which
\[
\frac{c_1^E(X\otimes M^{\otimes n})}{\lambda^n}\longrightarrow 0
\]
is closed under the operations defining a thick tensor ideal. Most of these closure checks are routine. For a short exact sequence $0\to A\to B\to C\to0$, tensor with $M^{\otimes n}$ and apply Lemma~\ref{lem:core-dimension-bounds}. Dividing by $\lambda^n$ shows that if two terms satisfy the condition, so does the third.
\end{proof}
\subsection{The cut lemma}
For $\alpha\in k^r$, let $C(\alpha)$ be the $kE$-module $k[t]_{<p}$ on which $g_i$ sends $t$ to $t+\alpha_i$. Its support is
\begin{equation}\label{eq:translation-support}
\mathcal V_E(C(\alpha))=\bigl\{[w]:\textstyle\sum_i \alpha_i w_i=0\bigr\}=\mathbb P(\ker\alpha),
\end{equation}
where we view $\alpha$ as a linear functional on $k^r$.
Indeed, put $\delta=\sum_i \alpha_i w_i$. For $1\le j<p$, the coefficient of $t^{j-1}$ in $u_w(t^j)$ is $j\delta$, and the other terms have smaller degree. If $\delta\ne0$, then $u_w^{p-1}(t^{p-1})=(p-1)!\delta^{p-1}\ne0$, giving a single Jordan block of size $p$. If $\delta=0$, the degree drops by at least two at each application, so $u_w^{p-1}=0$.

Fix $\alpha,\beta\in k^r$ and let $C=k[z][t]_{<p}$, where $g_i$ fixes $z$ and sends $t$ to $t+\alpha_i+z\beta_i$. Write $C_c=C(\alpha+c\beta)$ and $C_\infty=C(\beta)$ for the fibres at $c\in k$ and infinity, respectively. Applying~\eqref{eq:translation-support} gives
\[
\mathcal V_E(C_c)=\mathbb P(\ker(\alpha+c\beta)),\qquad
\mathcal V_E(C_\infty)=\mathbb P(\ker\beta).
\]

Write $D_j\subseteq C$ for the polynomials of total degree at most $j$. For $j\ge p-1$ and $c\in k$, we have isomorphisms of $kE$-modules
\[
D_{j+1}/(z-c)D_j\cong C_c,\qquad D_{j+1}/D_j\cong C_\infty.
\]
Evaluation at $z=c$ maps $D_{j+1}$ onto $C_c$ with kernel $(z-c)D_j$. For the second isomorphism, send the class of $z^{j+1-i}t^i$ to $t^i$ for $0\le i<p$. This is $E$-equivariant since only terms of total degree $j+1$ survive modulo $D_j$.

For a finite-dimensional $kE$-module $X$, set $K=k(z)$ and
\[
B:=K[t]_{<p}\otimes_k X\cong K\otimes_{k[z]}(C\otimes_k X).
\]

\begin{lemma}\label{lem:finite-dimensional-lifting}
Assume $X\ne0$ and let $V$ be an $\ell$-dimensional $KE$-module. Given a finite-dimensional $kE$-submodule $W\subseteq B\otimes_K V$, there exists a finite-dimensional $kE$-submodule $L$ with $W\subseteq L\subseteq B\otimes_K V$ admitting a filtration of length $\ell$. Each successive quotient is isomorphic to $D_j\otimes_k X$ for some $j\ge p-1$.
\end{lemma}
\begin{proof}
We induct on $\ell$. For $\ell=0$, take $L=0$. For $\ell>0$, choose a simple quotient $K$ of $V$ with kernel $V'$. Tensoring with $B$ over $K$ gives
\[
 0\longrightarrow B\otimes_K V'\longrightarrow B\otimes_K V
 \xrightarrow{\pi} B\longrightarrow 0.
\]

Choose a nonzero $h\in k[z]$ that clears the denominators of a $k$-basis of $\pi(W)$. Take $j\ge p-1$ large enough that $h\pi(W)\subseteq D_j\otimes_k X$. Multiplication by $1/h$ defines an injective $kE$-module homomorphism $\Phi:D_j\otimes_k X\to B$, since $E$ fixes $1/h$. Its image contains $\pi(W)$.

Choose lifts under $\pi$ of a $k$-basis of $\Phi(D_j\otimes_k X)$, and let $T$ be the $kE$-submodule generated by $W$ and these lifts. Then $T$ is finite-dimensional over $k$ and $\pi(T)=\Phi(D_j\otimes_k X)$.

Now $T\cap\ker\pi$ is a finite-dimensional $kE$-submodule of $B\otimes_K V'$, and $\dim_K V'=\ell-1$. By induction, there exists a finite-dimensional $kE$-submodule $L'$ with $T\cap\ker\pi\subseteq L'\subseteq B\otimes_K V'$, admitting a filtration of length $\ell-1$ with successive quotients of the desired form.

Put $L=T+L'$. Then $W\subseteq L$. Since $T\cap\ker\pi\subseteq L'\subseteq\ker\pi$, the restriction of $\pi$ to $L$ has image $\pi(T)$ and kernel $L'$. Thus
\[
 L/L'\cong\pi(T)=\Phi(D_j\otimes_k X)\cong D_j\otimes_k X.
\]
Appending $L$ to the filtration of $L'$ gives the desired filtration.
\end{proof}

\begin{lemma}[Cut lemma]\label{lem:cut-lemma}
Let $X$ and $M$ be finite-dimensional $kE$-modules and let $\lambda>0$. If
\[
\frac{c_1^E(X\otimes M^{\otimes n})}{\lambda^n}\not\longrightarrow 0,
\]
then for some $c\in k\cup\{\infty\}$,
\[
\frac{c_1^E(C_c\otimes X\otimes M^{\otimes n})}{\lambda^n}\not\longrightarrow 0.
\]
\end{lemma}
\begin{proof}
For the sake of contradiction, suppose that the ratio tends to zero for every fibre. Set
\[
u_n=c_1^E(D_{p-1}\otimes_k X\otimes M^{\otimes n}).
\]
The module $D_{p-1}$ has full support. Indeed, for every direction $[w]$, the operator $u_w$ kills $1,z,\ldots,z^{p-1}$, so it has at least $p$ Jordan blocks. If $D_{p-1}$ were free in that direction, every block would have size $p$, giving $\dim D_{p-1}\ge p^2$. But $\dim D_{p-1}=p(p+1)/2<p^2$. By Theorem~\ref{thm:support-properties}(1), $D_{p-1}\otimes_k X$ has the same support as $X$. Hence Lemma~\ref{lem:support-comparison} gives $u_n/\lambda^n\not\to0$.

To get a contradiction, it suffices to find integers $a\ge1$ and $0\le\ell<\lambda^a$ such that
\begin{equation}\label{eq:cut-recurrence}
u_{n+a}\le\ell u_n+o(\lambda^n).
\end{equation}
Write the error term as $e_n$, so that $e_n/\lambda^n\to0$. Applying the recurrence at $n+(j-1)a$, dividing by $\lambda^{n+ja}$, and iterating gives
\[
\begin{aligned}
\frac{u_{n+ja}}{\lambda^{n+ja}}
&\le \frac{\ell}{\lambda^a}
     \frac{u_{n+(j-1)a}}{\lambda^{n+(j-1)a}}
   + \frac{e_{n+(j-1)a}}{\lambda^{n+ja}}\\
&\le \left(\frac{\ell}{\lambda^a}\right)^j
     \frac{u_n}{\lambda^n}
   + \sum_{i=0}^{j-1}
     \left(\frac{\ell}{\lambda^a}\right)^{j-1-i}
     \frac{e_{n+ia}}{\lambda^{n+(i+1)a}}.
\end{aligned}
\]
For fixed $n$, the first term tends to zero as $j\to\infty$. The second term can be made arbitrarily small by choosing $n$ large, since $e_n/\lambda^n\to0$ and $\sum_{i=0}^{\infty}(\ell/\lambda^a)^i<\infty$. Iterating along each residue class modulo $a$ then gives $u_n/\lambda^n\to0$, the desired contradiction.

We now construct the factorization needed to prove~\eqref{eq:cut-recurrence}. Write $m=\dim_K B$. By our assumption at $c=0$, choose $a\ge1$ such that
\begin{equation}\label{eq:cut-choice-of-a}
m\,c_1^E(C_0\otimes X\otimes M^{\otimes a})<\lambda^a.
\end{equation}
Decompose $B\otimes_k M^{\otimes a}=F\oplus Q$ as $KE$-modules, where $F$ is free and $Q$ is the core. Use $1,t,\ldots,t^{p-1}$ as a basis of $K[t]_{<p}$, and fix $k$-bases of $X$ and $M^{\otimes a}$. Each generator $g_i$ sends $t$ to $t+\alpha_i+z\beta_i$. Thus, the matrix representation of $g_i$ on $B\otimes_k M^{\otimes a}$ has entries in $k[z]$, and so does the matrix representation of the group norm $N_E:=\sum_{g\in E}g$. Setting $z=0$ gives the matrix representation of $N_E$ on $C_0\otimes X\otimes M^{\otimes a}$. Its rank at $z=0$ is at most its rank over $K$. Since the two modules have the same dimension over their respective fields, the formula $\dim\operatorname{core}(Y)=\dim Y-|E|\operatorname{rank}(N_E|_Y)$ gives
\begin{equation}\label{eq:cut-core-bound}
\begin{aligned}
\dim_K Q
&=\dim_K(B\otimes_k M^{\otimes a})
  -|E|\operatorname{rank}_K\!\left(N_E\text{ on }B\otimes_k M^{\otimes a}\right)\\
&\le \dim_K(B\otimes_k M^{\otimes a})
  -|E|\operatorname{rank}_k\!\left(N_E\text{ on }C_0\otimes X\otimes M^{\otimes a}\right)\\
&=c_1^E(C_0\otimes X\otimes M^{\otimes a}).
\end{aligned}
\end{equation}
Fix a $K$-basis $b_1,\ldots,b_m$ of $B$. Under the identification $B\otimes_k M^{\otimes a}\cong B\otimes_K(K\otimes_k M^{\otimes a})$, write each vector in a $K$-basis of $Q$ as $\sum_i b_i\otimes_K v_i$. Let $V\subseteq K\otimes_k M^{\otimes a}$ be the $K$-span of all the $v_i$ occurring in these expansions. It is the smallest $K$-subspace with $Q\subseteq B\otimes_K V$. For each $g\in E$, we have $Q=gQ\subseteq gB\otimes_K gV=B\otimes_K gV$, so minimality gives $V\subseteq gV$. Since $\dim_K gV=\dim_K V$, we have $gV=V$. Thus $V$ is a $KE$-module, and using~\eqref{eq:cut-choice-of-a} and~\eqref{eq:cut-core-bound}, we have
\[
\ell:=\dim_K V\le m\dim_K Q<\lambda^a.
\]
Apply Lemma~\ref{lem:finite-dimensional-lifting} to the projection of $D_{p-1}\otimes_k X\otimes M^{\otimes a}$ onto $Q$. This gives a finite-dimensional $kE$-submodule $L\subseteq B\otimes_K V$ containing the projected image, with exactly $\ell$ filtration quotients, each isomorphic to $D_j\otimes_k X$ for some $j\ge p-1$. We now show that the projection onto $F$ lies in a finite free $kE$-submodule of $F$. Fix a free $KE$-basis $e_1,\ldots,e_s$ of $F$. Every vector in this projected image can be written as
\[
v=\left(\sum_{g\in E}c_{1,g}\,g\right)e_1
+\cdots+
\left(\sum_{g\in E}c_{s,g}\,g\right)e_s,
\qquad c_{j,g}\in K.
\]
Choose a $k$-basis of the projected image, write each basis vector as above, and let $A\subseteq K$ be the $k$-span of all the $c_{j,g}$. Set
\[
P=\left\{\sum_{j=1}^{s}\left(\sum_{g\in E}c_{j,g}\,g\right)e_j
\;\middle|\;c_{j,g}\in A\text{ for all }j,g\right\}.
\]
By construction, $P$ contains the projected image. If $a_1,\ldots,a_t$ is a $k$-basis of $A$, then the elements $a_i e_j$, for $1\le i\le t$ and $1\le j\le s$, form a free $kE$-basis of $P$.

Clearing the denominators of $P$ and $L$ by a single nonzero $f\in k[z]$ gives, for some $d\ge p-1+\deg f$, a factorization
\begin{equation}\label{eq:cut-factorization}
D_{p-1}\otimes_k X\otimes M^{\otimes a}
\xrightarrow{(\operatorname{pr}_F,\operatorname{pr}_Q)}
P\oplus L
\xrightarrow{(v,w)\mapsto f(v+w)}
D_d\otimes_k X\otimes M^{\otimes a}.
\end{equation}
The composite is multiplication by $f$. Its cokernel is $(D_d/fD_{p-1})\otimes_k X\otimes M^{\otimes a}$.

We now bound the core dimension of the cokernel after tensoring with $M^{\otimes n}$. Set $h=\deg f$ and write $f=\eta(z-c_1)\cdots(z-c_h)$ with $\eta\in k^\times$. Multiplication by the linear factors gives the chain
\[
D_{p-1}\xrightarrow{\cdot(z-c_1)}D_p
\xrightarrow{\cdot(z-c_2)}\cdots
\xrightarrow{\cdot(z-c_h)}D_{p-1+h}.
\]
The image of the composite is $fD_{p-1}$. Taking the image of each stage under the remaining maps gives
\[
fD_{p-1}\subseteq (z-c_2)\cdots(z-c_h)D_p
\subseteq\cdots\subseteq D_{p-1+h}.
\]
The successive quotients are $C_{c_1},\ldots,C_{c_h}$. Append the ordinary inclusions from $D_{p-1+h}$ to $D_d$, each with quotient $C_\infty$. By the third isomorphism theorem, dividing the chain by $fD_{p-1}$ gives a filtration of $D_d/fD_{p-1}$ with the same quotients. Tensoring with $X\otimes M^{\otimes(n+a)}$ and applying the first inequality of Lemma~\ref{lem:core-dimension-bounds} along this filtration gives
\[
\begin{aligned}
&c_1^E\bigl((D_d/fD_{p-1})\otimes_k X\otimes M^{\otimes(n+a)}\bigr)\\
&\quad\le \sum_{i=1}^{h}c_1^E\bigl(C_{c_i}\otimes X\otimes M^{\otimes(n+a)}\bigr)\\
&\qquad{}+\bigl(d-(p-1)-h\bigr)c_1^E\bigl(C_\infty\otimes X\otimes M^{\otimes(n+a)}\bigr).
\end{aligned}
\]
By our assumption on the fibres, each core dimension on the right is $o(\lambda^{n+a})=o(\lambda^n)$. Hence the sum of the $d-(p-1)$ terms is also $o(\lambda^n)$.

Applying the factorization bound of Lemma~\ref{lem:core-dimension-bounds} to~\eqref{eq:cut-factorization} after tensoring with $M^{\otimes n}$ gives
\[
\begin{aligned}
u_{n+a}
&\le c_1^E\bigl((P\oplus L)\otimes M^{\otimes n}\bigr)\\
&\quad+(|E|-1)c_1^E\bigl((D_d/fD_{p-1})\otimes_k X\otimes M^{\otimes(n+a)}\bigr)\\
&=c_1^E(L\otimes M^{\otimes n})+o(\lambda^n).
\end{aligned}
\]
For each fixed $j\ge p-1$, the chain of ordinary inclusions $D_{p-1}\subseteq\cdots\subseteq D_j$ has $j-p+1$ successive quotients, each isomorphic to $C_\infty$. Hence, after tensoring with $X\otimes M^{\otimes n}$ and applying subadditivity along this filtration, we obtain
\[
c_1^E(D_j\otimes_k X\otimes M^{\otimes n})\le u_n+o(\lambda^n).
\]
Finally, tensoring the filtration of $L$ with $M^{\otimes n}$ and applying subadditivity to its $\ell$ successive quotients gives $c_1^E(L\otimes M^{\otimes n})\le\ell u_n+o(\lambda^n)$. This proves~\eqref{eq:cut-recurrence} and gives the desired contradiction.
\end{proof}

\subsection{Attainment for elementary abelian groups}
Let $H\cong C_p^h$ with $\mathbb F_p$-basis $g_1,\ldots,g_h$.

\begin{theorem}\label{thm:steinberg-directions}
Let $[w]=[w_1:\cdots:w_h]\in\mathbb P^{h-1}(k)$ have $\mathbb F_p$-linearly independent coordinates. Then there is an embedding $\iota:H\hookrightarrow(k,+)$ such that $[w]\in\mathcal V_H(S_\iota)$.
\end{theorem}
\begin{proof}
By Coulembier and Flake's Lemma~2.2~\cite{CoulembierFlake}, choose $\mathbb F_p$-linearly independent $a_1,\ldots,a_h\in k$ satisfying $\sum_{i=1}^h w_i a_i^{p^j}=0$ for $0\le j\le h-2$. Then $g_i\mapsto a_i$ defines an embedding $\iota:H\hookrightarrow(k,+)$, and their Corollary~4.2.7~\cite{CFsupport} gives $\mathcal V_H(S_\iota)=\{[w]\}$.
\end{proof}

\begin{theorem}\label{thm:elementary-attainment}
\setlength{\emergencystretch}{1em}
Let $E$ be a nontrivial elementary abelian $p$-group and let $M$ be a finite-dimensional $kE$-module. There exist a nontrivial subgroup $H\le E$ and an embedding $\iota:H\hookrightarrow(k,+)$ such that
\[
\gamma_E(M)=\kappa_\iota(M|_H).
\]
\end{theorem}
\begin{proof}
Set $\lambda=\gamma_E(M)$. For every candidate $(H,\iota)$, the two formulas in~\eqref{eq:benson-symonds} give
\[
0\le\kappa_\iota(M|_H)\le\gamma_H(M|_H)\le\lambda,
\]
since $\kappa_\iota$ is a positive core-bounded species. If $\lambda=0$, any subgroup of order $p$ and any embedding attain it. Suppose $\lambda>0$. Choose a nontrivial subgroup $H\le E$ of smallest rank for which $\gamma_H(M|_H)=\lambda$. Write $h=\operatorname{rank}H$ and $N=M|_H$.

Start with $X=k$ and $L=k^h$. Since $\lambda=\inf_{n\ge1}c_1^H(N^{\otimes n})^{1/n}$, we have $c_1^H(X\otimes N^{\otimes n})/\lambda^n\ge1$ for every $n$. We now reduce the dimension of $L$ while keeping $\mathcal V_H(X)\subseteq\mathbb P(L)$ and keeping this ratio from tending to zero.

If $\dim L\ge2$, choose two independent linear functionals on $L$ and extend them to functionals $\alpha,\beta$ on $k^h$. Use their coordinates to form the family in Lemma~\ref{lem:cut-lemma}. That lemma gives a fibre $C_c$ for which the ratio for $C_c\otimes X$ still does not tend to zero. By~\eqref{eq:translation-support}, $C_c$ has support $\mathbb P(\ker(\alpha+c\beta))$ for finite $c$, and $\mathbb P(\ker\beta)$ at infinity. By Theorem~\ref{thm:support-properties}(1), replacing $X$ by $C_c\otimes X$ puts its support inside the projectivization of a hyperplane of $L$. After $h-1$ such cuts, we have a direction $[w]$ and a module $X$ with
\[
\mathcal V_H(X)\subseteq\{[w]\},\qquad
\frac{c_1^H(X\otimes N^{\otimes n})}{\lambda^n}\not\longrightarrow0.
\]

We claim that $w_1,\ldots,w_h$ are linearly independent over $\mathbb F_p$. Otherwise choose $0\ne b\in\mathbb F_p^h$ with $\sum_i b_iw_i=0$, and let $J$ be the kernel of the surjection $H\to\mathbb F_p$ sending $g_i$ to $b_i$. The action on $C(b)$ factors through $H/J\cong(\mathbb F_p,+)$, where $1$ acts by translation by $1$. By~\eqref{eq:translation-support} for this cyclic quotient, the unique direction $[1]$ lies outside the support of $C(b)$. Thus $C(b)$ is free over $k[H/J]$, and since it has dimension $p$, it is free of rank one. Hence $C(b)\cong k[H/J]$ as $kH$-modules. Applying~\eqref{eq:translation-support} to $H$, the relation $\sum_i b_iw_i=0$ gives $[w]\in\mathcal V_H(k[H/J])$.

Since $w\ne0$, such a relation requires $h\ge2$. Thus $J$ has rank $h-1\ge1$, and minimality of $H$ gives $\gamma_J(N|_J)<\lambda$. Also $k[H/J]\otimes N^{\otimes n}\cong\operatorname{Ind}_J^H((N|_J)^{\otimes n})$. Induction preserves projectives and multiplies dimensions by $[H:J]=p$, so
\[
\frac{c_1^H(k[H/J]\otimes N^{\otimes n})}{\lambda^n}
\le p\,\frac{c_1^J((N|_J)^{\otimes n})}{\lambda^n}\longrightarrow0.
\]
The limit follows since the $n$th root of the core dimension on the right tends to $\gamma_J(N|_J)<\lambda$. Now $\mathcal V_H(X)\subseteq\{[w]\}\subseteq\mathcal V_H(k[H/J])$, so Lemma~\ref{lem:support-comparison} would force the ratio for $X$ to tend to zero as well. This contradiction proves the claim.

By Theorem~\ref{thm:steinberg-directions}, choose an embedding $\iota:H\hookrightarrow(k,+)$ such that $[w]\in\mathcal V_H(S_\iota)$. Write $q=|H|$ and $m=q/p$. If $\kappa_\iota(N)<\lambda$, applying Lemma~\ref{lem:tilting-core-estimate} to the tilting lift $U_{N^{\otimes n}}$ of $S_\iota\otimes N^{\otimes n}$ and using multiplicativity of $\kappa_\iota$ gives
\[
\begin{aligned}
\frac{c_1^H(S_\iota\otimes N^{\otimes n})}{\lambda^n}
&\le \frac{(q-1)F_q(U_{N^{\otimes n}})}{\lambda^n}\\
&=(q-1)F_q(\operatorname{Sym}^{m-1}V)
\left(\frac{\kappa_\iota(N)}{\lambda}\right)^n\longrightarrow0.
\end{aligned}
\]
Since $\mathcal V_H(X)\subseteq\mathcal V_H(S_\iota)$, Lemma~\ref{lem:support-comparison} again contradicts the choice of $X$. Thus $\kappa_\iota(M|_H)=\lambda$, as required.
\end{proof}

\end{document}